\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}{\operatorname{av}}

\newcommand{\A}{\mathop{\rm Alt}}
\newcommand{\HH}{\mathsf H}
\newcommand{\KL}{\mathsf D}
\newcommand{\eps}{\epsilon}
\newcommand{\calF}{\mathcal F}
\title{Uniform Slice Turns Mix the Ordinary Rubik's Cube\\at the Diameter Scale}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{2 January 2027}
\hypersetup{pdftitle={Uniform Slice Turns Mix the Ordinary Rubik's Cube at the Diameter Scale},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
On the ordinary $n\times n\times n$ Rubik's Cube, independently choose a uniform slice and a uniform nonidentity turn. We prove total variation cutoff at
$\tfrac14\log(24!/(4!)^6)\,n^2/\log n$ for both parities of $n$. This is the asymptotic diameter. We adapt Hough's method for labelled quarter turns by randomizing invisible labels within each colour. We bound a collision probability after subgroup averaging, then charge the cost of selecting the subgroup from the endpoint. The transition between any two fixed error levels takes at least order $\sqrt{n/\log n}$ moves. For a rule which repeats its last slice with probability $r$ and otherwise chooses uniformly among the other slices, the mixing time is multiplied asymptotically by $(3+r)/(3(1-r))$. The estimate is uniform for $0\le r<1$.
\end{abstract}

\section{The rule and the two scales}
Work in a fixed frame. Every one of the $3n$ individual slices is eligible, including middle slices. One step chooses uniformly among the $9n$ turns of $90^\circ,180^\circ,270^\circ$. Write $P$ for this transition, $\pi$ for uniform measure on reachable colourings, and $t_n(\eps)$ for the first integer time when total variation distance is at most $\eps$. We allow either the solved start or the maximum distance over starting states. Write $D_n$ for God's number from the solved state in this metric. Set
\[
 M=24!/(4!)^6,\qquad L=\log M,\qquad b_n=n^2/\log n.
\]
Logarithms are natural. The order of the diameter was established in \cite{demaine}. For an explicit algorithm with a larger leading constant see \cite{mr}. By Guerrieri \cite[Theorem 7.32 and Corollary 7.41]{g}, $D_n\sim (L/4)b_n$. The same limit is also stated in \cite{phal}. Allowing a final rotation changes the distance by at most $O(n)$.
\begin{theorem}\label{main}
For fixed $0<\eps<1$ and both parities of $n$,
\[
 t_n(\eps)=\frac L4 b_n+O_\eps\!\left(\frac{n^2\log\log n}{(\log n)^2}\right),
 \qquad \frac{t_n(\eps)}{D_n}\longrightarrow 1.
\]
For $0<\alpha<\beta<1$ fixed, $t_n(\alpha)-t_n(\beta)=\Omega_{\alpha,\beta}(\sqrt{n/\log n})$.
\end{theorem}

In particular an additive $o(1)$ estimate against the same diameter cannot hold for all fixed levels. For one specified level such an estimate would imply eventual exact equality. We do not decide that equality. The theorem gives no estimate at $n=3$.

\begin{theorem}\label{repeat}
Choose the first slice uniformly. With probability $r=r_n$ repeat the previous slice, otherwise choose uniformly among the other $3n-1$. Keep independent uniform nonidentity powers. For $0\le r<1$ let $t_{n,r}(\eps)$ be the first crossing for the position alone. Then uniformly in $r$,
\[
 \frac{3(1-r)}{3+r}t_{n,r}(\eps)
 =\frac L4 b_n+O_\eps\!\left(\frac{n^2\log\log n}{(\log n)^2}\right).
\]
This also holds for the first time from which distance stays at most $\eps$. For fixed $0<r<1$ and $0<\alpha<\beta<1$, either convention gives
\[
 t_{n,r}(\alpha)-t_{n,r}(\beta)=\Omega_{r,\alpha,\beta}(n/\sqrt{\log n}).
\]
\end{theorem}

The independent rule has $r=1/(3n)$. It and the rule forbidding immediate repeats both attain the smallest possible leading constant by counting. Within this family the ratio to the diameter tends to one exactly when $r_n\to0$. Fixed positive $r$ incurs a constant penalty, for example $19/15$ at $r=1/6$.

These statements concern fixed error as the side length grows. The fixed $3\times3\times3$ face walk instead uses only the six outer faces. Its small-error exponential rate is studied in \cite{qu,long}. A finite-size gain or a gain of lower order in $n$ is compatible with identical leading constants here.

\paragraph{Inputs and organisation.}
Hough \cite{h} proves cutoff with $\log(24!/2)$ in place of $L$ for distinguished stickers and signed quarter turns, with a parity convention in discrete time. We follow the row entropy, timing and sparse projection arguments of that paper. We rederive the parts of its finite group description needed here (Lemmas 5 and 6 and Section 8.1) with explicit group-order checks, and give proofs of the product estimates needed from Lemmas 9 and 12. Sections~\ref{angles} and~\ref{memory} treat biased angles and repeated slices separately. The principal new estimate is \eqref{adapt}. In the labelled argument the linked diagonal on a spoke acts freely. For colours its orbit sizes vary. We keep enough invisible randomness to control the most concentrated smoothed law, while the timing estimate handles typical pairs of completions. Simply projecting the labelled mixing bound loses a factor $\log(24!/2)/L$.

\section{A labelled walk with hidden initial permutations}
Write $n=2N+2+\xi$ with $\xi\in\{0,1\}$. Use signed coordinates with boundary magnitude $N+1$, inner magnitudes $1,\ldots,N$ called depths, and zero only for odd sides. In continuous class time let each depth and the outer faces have independent clocks of rate one, and the middle slices a clock of rate $\xi/2$. At a ring choose uniformly among that class's turns. Thus total rate is $n/2$. At each nonzero depth there are 18 letters.

First work with even sides. The following description is from \cite[Section 2]{h}. Each pair $e=\{i,j\}$ of distinct depths has two centre orbits of size 24, with absolute coordinates $i,j,N+1$. Identify them by reflecting the boundary coordinate. Inner moves act identically on the two copies. Put
\[
 A=\A(24),\quad a=|A|,\quad J=A\times A,\quad
 \Delta=\{(v,v):v\in A\}.
\]
Each $J_e$ acts independently on its pair. Conditional on the corner action, the remaining labelled Haar data consist of independent own data at each depth (diagonal centres and wings, with $Q=a\,24!$ choices) and independent uniform pair permutations given their prescribed signs. Both signs on a pair equal the corner sign times the two wing signs. The same structure holds here since the new powers are squares of available generators.

\paragraph{Verification of the fibre description.}
Here and in the odd case, the core is the action on the positions fixed by all nonzero inner depths. For even sides these are the corners. For odd sides add the middle edges and face centres. At each depth the diagonal centres have absolute coordinates $\{i,i,N+1\}$ and the wing cubies have $\{i,N+1,N+1\}$. For odd sides add the centres $\{0,i,N+1\}$. Each of these lists has 24 positions. A wing position determines its orientation since the signed coordinate permutation taking the original cubie to that position must have determinant one and the two possible assignments of the boundary axes have opposite determinants.

Write $s_0$ for the corner permutation sign and $s_i$ for the wing sign. On diagonal centres the sign is $s_0$, on extra odd centres it is $s_0s_i$, and on each orbit of a pair it is $s_0s_i s_j$. To check these formulas it suffices to count four-cycles of a quarter turn. An outer turn has one on corners, one on each centre orbit and two on each wing set. A depth-$i$ turn has two on its diagonal centres, one on its wings, one on its extra centres if present, and one on each incident pair orbit. A middle turn has two on every extra set and acts trivially on the other noncore lists.

These restrictions give upper bounds on each fibre. For matching lower bounds use the following finite computations, all on coordinates of magnitudes $1,2,3$ and possibly zero. The script \texttt{groups.g} constructs permutations by quarter rotation and verifies the indicated orders.
\begin{enumerate}
\item Commutators between two depths act only on their pair, generate a group of order $a$ inside $\Delta$, and together with the conjugate by any outer quarter turn generate order $a^2$ inside $J$. Thus each $J_e$ is independently available. On a pair the parent letters conjugated by the group of leaf and face letters generate order $2a^2$, hence all pairs of permutations with equal signs. The checks use both assignments of depth roles.
\item On the own lists of one depth, the normal closure of its turns under depth and outer turns, also including middle turns for odd sides, has order $2a^{2+\xi}$. This fills the sign-allowed own data at fixed core. Indeed the conjugated depth turns fix the core and every other depth's own lists since all the lists are preserved by all moves. Their side effects on pairs are immaterial once the signs are right, since each $J_e$ is independently available.
\end{enumerate}
It follows that given any core value, the fibre is the full product of these choices subject to the displayed signs. This argument also identifies the private normal closure used below when two copies share the outer and middle clocks.

In each of the two centre orbits of every pair choose independently a uniform even permutation preserving its six sets of four equal colours. The group of choices has size $a/M$. Start the labelled walk with this product on all pairs and identity elsewhere. This leaves the observed solved cube unchanged. For a general initial position $g$, start with the product followed by $g$ and translate on the left by $g^{-1}$ for analysis. This merely conjugates the initial subgroups inside each pair, giving arbitrary partitions into six fours. We allow these throughout. A labelled upper bound from this random start gives the desired colour bound by first undoing the left translation and then projecting, since the fibres of the colour map are cosets of equal size. Also each of the $N(N-1)$ individual orbits admits $M$ independent colour patterns, by transitivity of $A$ and the presence of the $J_e$. Hence at time $t$ in discrete steps the distance is at least
\begin{equation}\label{count}
 1-(9n)^t M^{-N(N-1)} .
\end{equation}

\section{The effect of good letters on a colour pattern}
For one target depth $i$ and parent depth $j$, let $K_{b,j}$ be generated by the commutators $vbv^{-1}b^{-1}$ for all parent letters $v$, with $b$ a fixed target letter. Use chronological products. For a set $B$ of target letters let $K_{B,j}$ be generated by their groups. These groups lie in $\Delta$. Throughout, products indexed by parents act independently on their respective spokes.

\begin{lemma}\label{orbit}
On the first orbit of the pair, every colouring with four occurrences of each colour has $K_{B,j}$-orbit of size at least $M^{|B|/18}$.
\end{lemma}
\begin{proof}
Partition the 24 positions into three sets of eight by the axis carrying magnitude $j$. For a target letter on axis $i'$ the two sets indexed by the other axes are involved. Each consists of two four-cycles of parent quarter turns distinguished by the sign of the parent coordinate. Each cycle meets the support of $b$ in exactly one point $x$ by the signed-coordinate description (the determinant fixes the remaining sign). For each of the three nonzero powers on this cycle the commutator is a three-cycle on $x,v^{-1}x,b^{-1}x$. Thus all four points of the cycle are connected to $b^{-1}x$. A half turn interchanges the two signs within each involved eight, and a quarter turn cycles the four signed parent axes. The resulting components are therefore two eights or one sixteen, respectively, with the remaining eight fixed pointwise.

Three-cycles on a connected family of triples generate the alternating group of its union. Indeed start with one triple. A new triple meeting the existing set in two points adds one point by conjugation and inversion. If it meets in one, conjugating it to replace the common point and multiplying by an inverse produces a triple with two old points and one new one. This also explains why disjoint components give independent alternating groups.

For a component of size $k$ divisible by four, $k\ge8$, the number of arrangements is at least $m_k=k!/24^{k/4}$, since multiplicity factorials have maximal product when counts are filled to four, by transferring one unit from a smaller positive count to a larger count below four. In case all colours were distinct the alternating orbit would be smaller by two, but $k>6$ ensures a repeated colour. The possibilities below follow by taking unions. With only half turns on a single axis there are at most two letters. Using two or more such axes covers all three eights. Quarter turns on two axes already connect everything.
\begin{center}
\begin{tabular}{lrr}
\toprule
Nontrivial components & Maximum $|B|$ & Minimum orbit bound\\\midrule
$8,8$ & 2 & $m_8^2$\\
$8,8,8$ & 6 & $m_8^3$\\
$16$ & 6 & $m_{16}$\\
$16,8$ & 10 & $m_{16}m_8$\\
$24$ & 18 & $M$\\\bottomrule
\end{tabular}
\end{center}
In each row the last entry to the power 18 is at least $M$ to the power in the middle column, by integer arithmetic. The empty set gives equality.
\end{proof}

\section{Conditional entropy and the short experiment}
We give the two dimension-independent estimates used below. The proofs follow the method of \cite[Lemmas 9 and 12]{h}. On a product of finite groups use counting measure and let $P_K$ be right averaging by $K$. Use $\KL$ for relative entropy and $\HH$ for Shannon entropy.

\begin{lemma}\label{products}
Let $K=\prod_j K_j$ with all factor sizes bounded. Suppose $U$ is a product of averages of translations satisfying
$I-U_jU_j^*\ge cz(I-P_{K_j})$, $0<z\le1$, with an optional deterministic translation on another coordinate. For a probability mass function $p$, set $E=\{p>e^d P_Kp\}$. Then
\[
 \langle \one_E\sqrt p,U\sqrt p\rangle\le e^{-c'zd}.
\]
Also, if $K_j$ is generated by the $K_{b,j}$ from a fixed finite list, $K_b=\prod_j K_{b,j}$ and $\Psi_H(p)=\KL(p\Vert P_Hp)$, then
\[
 \Psi_K(p)\le C\sum_b\Psi_{K_b}(p).
\]
The constants are independent of the number of coordinates.
\end{lemma}
\begin{proof}
Cauchy--Schwarz bounds the square of the first expression by the quadratic form of $UU^*$ on $\one_E\sqrt p$. By tensoring positive operator inequalities, $UU^*$ is dominated by the product of $\exp[-cz(I-P_{K_j})]$. On a single orbit with uniform probability measure, the square root of this last factor has norm at most one from $L^u$ to $L^2$, for $u=2-\gamma z$ with a sufficiently small fixed $\gamma>0$. Here are details. Uniformly over the bounded orbit sizes,
\[
 \|f\|_2^2-\|f\|_u^2\le C(2-u)\operatorname{Var}(f)
 \qquad(3/2\le u\le2).
\]
Indeed normalize a real $f$ to unit $L^2$ norm. The derivative in $u$ of the squared norm is bounded on this compact set, also at zero entries by continuity. Near either constant unit vector the derivative and its first derivatives in $f$ vanish at the constant, and its second derivatives are bounded there. Taylor's theorem gives the variance factor, since the squared distance to the nearer unit constant is at most twice the variance. Choose $\gamma$ so $C\gamma z\le1-e^{-cz}$. Mixed-norm Minkowski tensorizes this bound by successively applying the single-coordinate estimates and interchanging $L^u,L^2$ norms. Inside each product orbit the fraction occupied by $E$ is at most $e^{-d}$. H\"older costs $e^{-d(1/u-1/2)}$ in norm. Sum the squared estimates with the orbit sizes to recover counting measure.

For the entropy assertion, on a single orbit write $p$ for a normalized law there. Squared $L^2$ displacements of $\sqrt p$ under elements of $K_{b,j}$ are at most $4\Psi_{K_{b,j}}(p)$ by the triangle inequality through the invariant square root and the Hellinger bound. Every element of $K_j$ is a word of bounded length in these subgroups. Telescope and average to bound the squared distance to the constant subspace by $C\sum_b\Psi_{K_{b,j}}(p)$. This controls divergence to uniform by compactness and a quadratic expansion around uniform, since the orbit sizes are bounded.

Condition now on the product orbit. Smoothing $X$ by $K_b$ gives $Y$ by independent coordinate channels. Given $X_{<j}$, $Y_{<j}$ is independent of $Y_j$, so $\HH(Y_j\mid Y_{<j})\ge\HH(Y_j\mid X_{<j})$. Consequently the total entropy gain dominates the sum of the individual gains with the original prefixes revealed. Apply the one-coordinate inequality given those prefixes and sum by the chain rule. The gains equal the corresponding $\Psi$ by invariance on subgroup orbits. Averaging over product orbits proves the claim.
\end{proof}

\subsection{The row posterior}
Retain $m$ depths. Given the face calendar through time $T$, let $D_m(T)$ be mean relative entropy against Haar on the current corner fibre. For different initial partitions we use a uniformly random $m$-subset and average over it, with a uniformly random target in it. All conditional arguments keep these indices fixed until averaging. Put $D_0=0$. The marginal on any subset runs exactly its own clocks and faces. Write $X$ for target own data and the $m-1$ incident pairs, called spokes, $O$ for all the other data, and $\calF$ for the face calendar. The entropy chain rule gives
\begin{equation}\label{row}
 I_m=D_m-D_{m-1}=\log Q+2(m-1)\log a-\HH(X\mid O,\calF).
\end{equation}
Here and below conditional entropies include the indicated averaging. Given $O,\calF$ write $q$ for the conditional row law. A letter $b$ at the target is good at the sampled row if $q(Xb)\ge\lambda q(X)$, where $0<\lambda<e^{-1}$. Let $\beta$ be the fraction of bad letters. The two elementary relations of \cite[Lemmas 7 and 8]{h} are
\begin{align}
 -D'_m(T)&\ge m(\log(1/\lambda)-1)\E\beta(T),\label{prod}\\
 \E\KL(p_W\Vert g)&=I_m(T)-I_m(T+s).\label{transport}
\end{align}
In \eqref{prod} average $-\log r+r-1$ for $r=q(Xb)/q(X)$ over each depth clock. The letter fixes the background, the alphabet is inverse symmetric, and faces translate both laws. One may regularize by adding Haar mass before differentiating or work between jumps where the support is closed under inner moves. In \eqref{transport}, $p_W$ is the old row posterior transported by the future word $W$ of duration $s$ and $g$ is the new posterior given the new background and calendars. Knowing the word recovers the old background, proving the identity by conditional mutual information. Thus $I_m$ is decreasing between 0 and $Cm$, and the mean of \eqref{transport} over any time interval of length $h$ is at most $Cms/h$.

Let $B$ now be the good set at $T+s$. Include future faces in the conditioning and transport the old row by their product $F$ alone. Write $q^F$ for this law, $q_B$ for its further conditioning on the random set, $K_B=\prod_j K_{B,j}$, and $P_K$ for right averaging by $K$. Put $\Psi_K(p)=\KL(p\Vert P_Kp)$. For $s=o(1)$ and $d>0$ we have, in time mean on intervals of length $h$,
\begin{equation}\label{short}
 \E\Psi_{K_B}(q_B)\le C(1+d+me),\quad
 e=2s+Cms/(\lambda h)+2\lambda^{-1/2}\exp(-csd).
\end{equation}
Constants $c,C$ may change. We detail the applicability of \cite[Lemmas 9--13]{h}.

The letter test is always computed from the posterior before any extra disclosure of future inner turns. The law $q_B$ is used only to measure the information in the test result.

Discard a future face or target ring at cost at most $2s$. For a fixed $b$, the event $g(yb)\ge\lambda g(y)$ but $p_W(yb)<\lambda p_W(y)/4$ has conditional $p_W$-mass at most $32\KL(p_W\Vert g)/\lambda$. Indeed either $g(y)<9p_W(y)/16$ or $g(yb)\ge9\lambda p_W(y)/16$, so sum squared differences of square roots at $y$ and $yb$ and use injectivity. Otherwise goodness implies the old density at $xWbW^{-1}$ is at least $\lambda/4$ times that at $x$.

Average the conjugation over the independent future parents before imposing goodness. Its operator $U$ is a product over spokes with a deterministic own action. On a spoke only its own parent acts besides the absent target, and the own coordinate receives a deterministic translation. For each factor,
\[
 I-U_jU_j^*\ \ge\ cs(I-P_{K_{b,j}}).
\]
Indeed the empty parent path has mass $e^{-s}$ and each single letter mass $se^{-s}/18$. Their differences in the product with the adjoint give the generating commutators and inverses, so the finite orbit gaps suffice. Extend densities by zero to ambient permutation products if necessary. On $E_b=\{q^F>e^dP_{K_b}q^F\}$, with $K_b=\prod_jK_{b,j}$, Lemma~\ref{products} bounds
$\langle\one_{E_b}\sqrt{q^F},U\sqrt{q^F}\rangle$ by $\exp(-csd)$ in counting measure. The ratio event costs a factor $2/\sqrt\lambda$. Together with \eqref{transport} this bounds the mean joint probability of $b\in B$ and $XF\in E_b$ by $e$.

For fixed $b$, expanding $\Psi_{K_b}(q_B)$ around $q^F$ gives an upper bound by the $q_B$-mean of $\log(q^F/P_{K_b}q^F)$ plus $\KL(q_B\Vert q^F)$, since the projected divergence is nonnegative. The log ratio is at most $d$ outside $E_b$ and at most $(m-1)\log a$ everywhere. The mean divergence is at most $18\log2$ by the information in the set. Sum with indicators $b\in B$ and apply the second part of Lemma~\ref{products}. This comparison needs only a bounded list of finite generating families acting coordinatewise, which also holds for the 18 letters. This proves \eqref{short}.

\section{Timing after subgroup averaging}
Put $\ell=\log N$, $h=N/\ell^2$, and consider $h\le T\le C N/\ell$. We describe explicitly the version of the two-copy timing argument of \cite[Section 4.1--4.2]{h} used here. The target is called the leaf. Expose faces and a partial record of its clock. The parents remain independent. A completion supplies the hidden times, and the initial hidden permutations on incident pairs remain independent of the record.

\begin{lemma}\label{timing}
Except on a record event of probability at most $\exp(-N/\ell^C)$, there are $U\ge(1-1/\ell)T$ independent hidden uniform times in cells of width $1/\lceil\ell^4\rceil$. The leaf own data are fixed by the record and the exposed calendars. For two independent completions let $D$ be the sum of the absolute differences of corresponding times. On one spoke, average over a common parent path. For any bounded two-copy test $f$ of mean zero under first-copy $J$-averaging at fixed signs, the two outputs $Y_1,Y_2$ satisfy
\[
 |\E f(Y_1,Y_2)|\le C\|f\|_\infty \exp(-cD/\ell^{14}).
\]
The bound is uniform under fixed external translations preserving the fibres.
\end{lemma}
\begin{proof}
Divide time into unit intervals and those into the indicated cells, discarding end remainders. Reveal all counts and ordered marks. Use only cells containing one leaf ring and no face. All marks and counts here are those of the leaf and the exposed calendars, never of the parents. In the next $\lceil\ell^4\rceil$ whole units require the leaf-and-face walk on the finite pair template to spend at least half the uniform fraction at each state, ignoring cells containing leaf rings. Use the group generated by these letters, measuring relative to the incoming state. Occupations outside deleted cells are known if in cells with faces we disclose all leaf times. Left multiplication of the starting frame permutes the states.

For precision, the test uses the group generated by the leaf and outer marks on the pair, with one representative for each of the two depth roles if needed. The action is the same up to coordinate identification on all parents of a given role. A cell ending before the tested whole units cannot affect the test through the incoming frame. Given the calendars and the counts and ordered leaf marks, disclose times in noncandidate cells first. During a candidate cell there is no face, so its final frame is independent of the leaf time. All the subsequent choices of cells to keep are measurable at this stage. Thus conditioning on successful selection keeps the selected times independent and uniform, even when tested intervals overlap.

The finite background has a positive spectral gap since its quarter turns already generate it. The variance of each stationary occupation fraction over $b$ units is $O(1/b)$ by integration of exponential covariance, and any fixed starting point costs at most the group order in probability comparisons. The expected discarded fraction is $O(\ell^{-4})$, so the test fails with probability $O(\ell^{-4})$ by Chebyshev and Markov. Discard units with more than $\lceil\ell^2\rceil$ leaf rings. The expected loss per interior unit is $O(\ell^{-4})$ including non-singleton and face cells. Counts retained in units of one residue modulo $1+\lceil\ell^4\rceil$ are independent, bounded by $\lceil\ell^2\rceil$. For example, with $b=\lceil\ell^4\rceil$ the probability of a downward deviation $T/(3\ell(b+1))$ in a residue class is at most $\exp(-cT/\ell^{10})$ by Hoeffding's inequality. A union bound gives the stated exceptional probability, absorbing the end units. Reveal every unused time. Selection does not inspect the remaining times. On odd cubes we may also require no middle ring in each candidate cell, at the same cost.

Fix the record and the two completions before averaging a parent. Write $G_k(t)$ for the product of the leaf and face marks in copy $k$ up to time $t$. Move this product to the right, leaving each parent letter $v$ at its time conjugated to $G_k(t)vG_k(t)^{-1}$. Thus the parent clock drives a time-inhomogeneous symmetric walk on $\Gamma^2$ with simultaneous jumps in the two copies, where $\Gamma$ is defined below. These actions preserve the kernel of first-copy $J$-averaging by normality. On each selected mismatch of length $\delta$, the two frames are $g,gb$ in some order. On the following tested interval common frames occupy each background state for a positive fraction, since outside the deleted cells the two paths agree. Common conjugates of parent letters generate the common diagonal of
$\Gamma=\{(x,y)\in S_{24}^2:\mathrm{sgn}(x)=\mathrm{sgn}(y)\}$ by \cite[Lemma 6]{h}, using just quarter turns. Comparing a mismatch letter with the corresponding common one gives a commutator in just one copy. For every leaf mark, including a half turn, some parent gives a three-cycle in each orbit by Lemma~\ref{orbit}'s construction. Its normal closure under $\Gamma$ contains $J$ by simplicity of $A$ and independent conjugation in the two factors. The common diagonal then supplies $J$ in either copy.

Consequently the integrated positive generator on this stretch dominates $c\delta I$ on the indicated kernel, by taking the minimum gap over the finitely many generating lists. To pass to the time-ordered product, write $v'=-A(t)v$, $0\le A(t)\le CI$, on a stretch of length $b'=O(\ell^4)$. If $E=\int\langle v,A(t)v\rangle\,dt$, then $\sup_t\|v(t)-v(0)\|^2\le Cb'E$ and $\int\langle v(0),A(t)v(0)\rangle\,dt\le C(1+(b')^2)E$. The squared norm loss $2E$ is therefore at least $c\delta\|v(0)\|^2/\ell^8$. This estimate also holds in reversed time, as required when applying a transition operator to a terminal test. It uses the integrated form on each fixed vector and does not assume commuting generators. Partition stretches by unit residue and candidate index within the unit into $O(\ell^6)$ disjoint families, meaning stretches within each family do not overlap. One family captures at least $cD/\ell^6$ of the discrepancy. Multiply its contractions, using norm one bounds elsewhere, and compare norms on the fixed finite set. This proves the claim.
\end{proof}

\begin{lemma}\label{smooth}
For a fixed subset $B$ put $\beta_B=1-|B|/18$. Let $\pi_X$ be the uniform row reference given the background after transport by $F$. Suppose
\[
 v=L/(\ell-80\log\ell-1),\qquad T\ge h+(m-1)v.
\]
For a successful leaf record and fixed face calendars, the mean over the parent paths of the smoothed second moment satisfies
\begin{equation}\label{second}
 \E\int f_B^2\,d\pi_X\le C\exp(\beta_B L(m-1)).
\end{equation}
Here $f_B$ is the density after additionally disclosing the parent paths, their own background initial data and the leaf record, without conditioning on the event that $B$ is the good set.
\end{lemma}
\begin{proof}
Conditional on the disclosed data the own coordinate is fixed, contributing $Q$ to the normalized collision probability. Given that coordinate and the background, the reference is the product of the $m-1$ uniform sign fibres of size $a^2$. Use two independent completions, initial permutations and right smoothings, with shared parent histories. On a spoke let $y$ be its unhidden output including the future face product. If $H$ is its initial subgroup of size $(a/M)^2$, the randomized output is uniform on $HyK_{B,j}$. This set is the union of at least $M^{1-\beta_B}$ distinct right cosets of the form $Hy k$ by Lemma~\ref{orbit}, applied to the first colour pattern transported by $y$. Indeed $H$ consists exactly of even permutations in each factor preserving the chosen colours. Thus the normalized one-spoke equality probability, multiplying by $a^2$, is at most $M^{1+\beta_B}$ even with both unhidden outputs prescribed.

A second estimate is $1+C\exp(-cD/\ell^{14})$ after averaging over the parent. To see this, use as test the normalized equality probability minus one on equal-sign fibres, zero otherwise. Averaging the first output by $J$ makes it uniform on the fibre and kills this test. The signs agree in our two completions since the marks agree. More explicitly the test is a function of the two pair permutations, with the initial hidden permutations integrated out independently. The moving frames agree at the end because each hidden time is inside a cell free of faces. Multiplication by that final common frame and by $F$ preserves the centring under $J$. Apply Lemma~\ref{timing}. Conditional on the two leaf completions the parents are independent, so multiply the smaller bounds across the spokes. For $D>\ell^{18}$ the product is $1+o(1)$. Otherwise simplex volume and the bound $C\ell^4$ on each difference density give
\[
 \PP(D\le\ell^{18})\le (C\ell^{22}/U)^U
 \le \exp(-L(m-1)).
\]
Indeed $\log U\ge\ell-2\log\ell-O(1)$ and $(1-1/\ell)(\ell-24\log\ell-O(1))\ge\ell-80\log\ell-1$ for large $N$. This proves \eqref{second}.
\end{proof}

\subsection{Charging the choice of the subgroup}
We separate the two conditioning operations, since revealing parent histories after selecting good letters could introduce dependence. Write $\mathcal C$ for the old background, old face calendar and independent future face calendar. For the second moment refine $\mathcal C$ to $\mathcal D$ by revealing the leaf record, the parent histories and the hidden initial permutations off the row. The record success event depends only on the leaf and calendars. In Lemma~\ref{smooth} one averages over unrestricted parents given those calendars and the leaf record. The old background is determined by the disclosures and is integrated out in that average. No good-set decision is made under the refined posterior.

For each realization of $\mathcal D$, let $p$ be the conditional law of $XF$. For each possible set $b$ write $w_b=\PP(B=b\mid\mathcal D)$, $p_b$ for the law also given $B=b$, and $u_b=\beta_b L(m-1)$. Define
\[
 f_b=\frac{dP_{K_b}p}{d\pi_X},\qquad
 g_b=\frac{dP_{K_b}p_b}{d\pi_X},
\]
where in this paragraph $b$ is a set and $K_b$ its generated product group. Ignore zero weights for $g_b$. The pointwise domination $w_b g_b\le f_b$ holds even though the decision uses the endpoint. Jensen's inequality gives
\begin{align*}
 \sum_b w_b\KL(P_{K_b}p_b\Vert\pi_X)
 &\le \sum_b w_b\log\int g_b^2\,d\pi_X\\
 &\le \sum_b w_b u_b+2\HH((w_b))
    +\log\left(\sum_b e^{-u_b}\int f_b^2\,d\pi_X\right).
\end{align*}
On successful records average this bound, using Jensen on the last logarithm and \eqref{second} for each fixed set. In detail, the expectation of the sum inside the logarithm, given success, is at most $2^{18}C$. Both extra terms are $O(1)$ since there are only $2^{18}$ sets. On failure use the trivial $O(m)$ bound on divergence. Finally condition only on $\mathcal C,B$. The reference $\pi_X$ is $\mathcal C$-measurable and the smoothing operator is fixed at given $B$. Convexity therefore yields
\begin{equation}\label{adapt}
 \E\KL(P_{K_B}q_B\Vert\pi_X)\le L(m-1)\E\beta(T+s)+O(1).
\end{equation}
This is the step that uses both hidden labels and timing. The rare small-discrepancy event pays for one factor $M$ per spoke and the orbit bound pays for the good fraction of the other.

\section{Accumulation and smoothing of the full law}
Use $s=\ell^{40}/N$, $\lambda=\ell^{80}/N$, $d=N/\ell^{10}$. Conditioning on the chosen set increases mean divergence. Split the resulting divergence exactly into $\Psi_{K_B}(q_B)$ and the smoothed divergence, since the reference is invariant under $K_B$. Equations \eqref{short}, \eqref{adapt} and \eqref{prod} give
\[
 I_m(T)\le -vD_m'(T+s)+E_m(T),
 \qquad \av_{T\in[t,t+h]} E_m(T)\le C(1+N/\ell^{10})
\]
for $t\ge h+(m-1)v$ in the range used below. In fact $ms/(\lambda h)\le\ell^{-38}$ and $sd=\ell^{30}$. Smooth $D_m$ by $V_m(t)=\int_0^1 D_m(t+hx)\phi(x)\,dx$ for a smooth probability density supported inside $(0,1)$. Since $D_m=O(N^2)$, $\|V_m''\|_\infty\le CN^2/h^2$. Taylor expansion gives
\[
 V_m(t+v)\le V_{m-1}(t)+C(1+N/\ell^{10})+C(v^2+vs)N^2/h^2 .
\]
Sum at $t=h+(m-1)v$. Monotonicity and $D_0=0$ imply
\begin{equation}\label{deficit}
 D_N(2h+Nv)=O(N^2/\ell^{10}).
\end{equation}

For odd sides, condition also on middle turns. Deleting positions with zero coordinate recovers the even walk with the same clocks. As in \cite[Sections 8.1--8.3]{h}, the core comprises corners, middle edges and face centres. Each depth has one extra orbit of 24 centres with a prescribed sign. Given the core, uniform reference extends the even fibre by independent choices of size $a$ per depth. Thus the extra cost in \eqref{deficit} is at most $N\log a$, which is absorbed. The core in either parity mixes in class time tending to infinity, being a fixed finite continuous-time walk with all quarter turns present.

We detail the final conversion following \cite[Section 5]{h}. All densities below are relative to the uniform labelled fibre given the core. At time \eqref{deficit} discard density above $\exp(H_*)$, $H_*=N^2/\ell^6$, meaning discard its entire mass on that set. Mean mass lost is $O(\ell^{-4})$ since the integral of the positive log density under the law is at most its divergence plus one. Use two fresh intervals each of length $h$.

\paragraph{First interval.}
We require one subprobability measure of the fresh word with mass $1-O(N^{-3})$ and projected density at most $1+O(N^{-2})$ on every graph admitting an ordering with at most $d_0=\lfloor N/\ell^3\rfloor$ earlier neighbours per vertex. A projection retains own data at every depth and pair data on graph edges. The assertion is conditional on face and, where present, middle calendars, outside probability $O(N^{-3})$.

To prove it, use the records of Lemma~\ref{timing} with $T=h$ for every leaf, starting the fresh walk at identity without hidden permutations. The records fix own data, including odd extra centres. For a given leaf and a nonempty set of $j\le d_0$ parents, fix their histories and the leaf record. Take the density of the incident pair outputs on the prescribed sign fibres and apply $I-P_{J_e}$ in each coordinate. Call the result $b_S$. Expanding the squared norm integrates the product of the $j$ tests $a^2\one_{\{y_1=y_2\}}-1$ on equal-sign fibres against two completions. Averaging the parents and using Lemma~\ref{timing} gives, on a successful leaf record,
\[
 \E\|b_S\|_2^2\le C^j\E\exp(-cjD/\ell^{14})
 \le C^j(1+c'j/\ell^{18})^{-U}.
\]
The last inequality integrates the independent triangular differences. For unit uniforms the transform at $x$ is $2(x-1+e^{-x})/x^2\le(1+c'x)^{-1}$ for an absolute $c'>0$, by its expansion at zero, continuity and its tail. Thus the sum of the mean sup norms over all leaves and parent sets is smaller than any negative power of $N$, using $\|b_S\|_\infty\le a^j\|b_S\|_2$. Indeed for $j\le\ell^{18}$ the exponent dominates $j\log N$ since $U\gg\ell^{19}$. For $\ell^{18}<j\le\sqrt N$ it is at least $cU$, and above $\sqrt N$ it is at least $cU\ell$, whereas $j\log(CN)\le O(N/\ell^2)$.

Keep only histories with all records successful and the sum of those sup norms at most $N^{-3}$. Markov's inequality twice gives the stated loss and calendar exception. Also on typical calendars each individual own law has relative pointwise error $O(N^{-4})$. For clarity, in two copies with shared calendar and independent private depth turns, the joint finite group is the fibre product over the normal closure of private moves. Indeed private generators are available in each copy separately and diagonal generators supply all conjugations. This normal closure gives the full own fibre by \cite[Lemma 5 and Section 8]{h}. The joint walk converges exponentially on this fixed group since quarter turns have fixed positive rates. Its equality probability multiplied by the fibre size, less one, is the calendar mean of the conditional chi-square divergence. Markov's inequality and comparison of norms give the assertion.

For any such graph integrate in reverse vertex order. For each leaf impose only its local success and the norm test on subsets of its earlier neighbours. Global retention implies all these tests and earlier tests do not see later histories. Expanding the conditional density as one plus its centred components bounds the row by $1+N^{-3}$ given earlier paths and the record. Charge own data using their unconditional law given the calendar after dropping the local restriction. The resulting bound is $(1+N^{-3})^N(1+O(N^{-4}))^N$. This works for all graphs with the same retained measure. Multiplication by a fixed earlier group element transports the projected reference, so convolution with the trimmed law preserves the bound and the density cap.

\paragraph{Second interval.}
Let $Q_S$ project by $I-P_{J_e}$ for $e\in S$ and $P_{J_e}$ otherwise. These orthogonal projections sum to the identity and commute with all turns by normality. For a matching of $k$ edges in $S$, the positive inner generator dominates
$c\sum_{e\text{ in matching}}(I-P_{\Delta_e})$ by comparison with the bounded commutator words generating each linked diagonal and disjointness of the depths. The comparison generator commutes with the inner generator since inner actions normalize each linked diagonal. We can therefore extract its heat from each inner leg with a contracting remainder.

In a block of three class units with exactly one outer ring, a quarter turn in the middle unit, and no middle ring, there are inner legs of length at least one on either side. Such blocks occur independently with probability bounded below. The two extracted heats, separated by the face $f$, contract by at most $\rho^k$ on $Q_S$ for some fixed $\rho<1$. Indeed $\Delta_e$ and $f^{-1}\Delta_e f$ generate $J_e$ by \cite[Lemma 5]{h}. On the complement of constants the two finite heat operators, after conjugation of one, have no common norm-preserving vector. The factors multiply by the independent regular actions on the matched edges. Other pieces are contractions. Except with probability $\exp(-ch)$ the total contraction is at most $\exp(-chk)$ for every $S$ of matching number $k$.

For $1\le k\le d_0/4$, the endpoints of a maximum matching cover $S$. A uniform $d_0$-subset of vertices contains these endpoints with probability at least $(d_0/(2N))^{2k}$. All edges incident to that subset form an allowed graph. Averaging its squared projected norm therefore bounds the sum of the incoming squared norms for this $k$ by $(1+O(N^{-2}))(2N/d_0)^{2k}$. The contractions make their sum negligible. For larger $k$ the squared density cap estimate $\|f\|_2^2\le\exp(H_*)$ suffices since $hd_0\gg H_*$. The empty component has squared norm at most $1+O(N^{-2})$ from the first interval. We have mass $1-o(1)$ in mean and squared norm at most $1+o(1)$ on typical calendars. Cauchy--Schwarz, restoration of discarded mass and core mixing give $o(1)$ total variation at class time $Nv+4h$.

\section{Integer times and the width of the transition}\label{integer}
The last bound is for a Poisson number of moves of mean $t=(n/2)(Nv+4h)$. We include the transfer since the uniform three-angle law simplifies it. On the labelled group the step operator is self-adjoint with spectrum in $[-1/3,1]$, since each slice averages its three nonidentity powers. Thus $\|(I-P)P^j\|_{2\to2}\le C/j$. Put $s_*=\lceil n^{3/2}\rceil$, $w=\lceil n^{5/4}\rceil$, $r=\lceil t\rceil+s_*$ and let $K$ be Poisson of mean $t$ independent of the walk. For $0\le f\le1$, on $|K-t|\le w$ the difference between $P^{r-K}f(X_K)$ and $P^{s_*}f(X_K)$ is bounded by
\[
 G(X_K),\qquad
 G=\min\left(1,\sum_{|j-s_*|\le w+2}|(I-P)P^jf|\right).
\]
The Haar mean of $G$ is $O(w/s_*)$, so its expectation at $X_K$ is $o(1)$. Conditional on $K\le r$ the Markov property at each possible $K$ gives the required comparison with $X_r$, with the exceptional probability $O(t/w^2)=o(1)$. Thus $X_r$ is within $o(1)$ of Haar. Projection, expansion of $v$, and \eqref{count} prove the first assertion of Theorem~\ref{main}.

For comparison, Chen and Saloff-Coste \cite[Theorem 3.4]{cs} give a square-root obstruction for fixed laziness or continuous time. Here the step law has no holding move and the smoothing probability we extract depends on $n$.

For the second assertion observe that $P^2$ assigns probability $1/(9n)$ to the identity from immediate cancellation, and contains at least $(2/(9n))P$ from two turns on a common slice adding to a nonzero angle. Consequently
\[
 P^2=p(I+P)/2+(1-p)R,\qquad p=2/(9n),
\]
with $R$ stochastic and commuting with $P$. In $\lfloor t/2\rfloor$ blocks let $J_*$ count the choices of the first term. Given $J_*$, the number of additional $P$ steps is binomial with parameters $J_*,1/2$. One extra step shifts that binomial by one, at total variation cost equal to its largest atom, at most $C/\sqrt{1+J_*}$. The other steps have the same kernel in both laws. By binomial concentration, for any initial law $\mu$,
\[
 \|\mu P^{t+1}-\mu P^t\|_{\TV}\le C\sqrt{n/t}.
\]
The same bound controls the change of maximum distance. Telescope from $t_n(\beta)-1$ to $t_n(\alpha)$, using the first assertion to bound the stepwise change throughout. This proves the width bound.

\section{Other angle distributions}\label{angles}
Let each turn be a half turn with fixed probability $p$, with the remaining probability shared equally by the two quarter turns. The slices are independent and uniform.
\begin{corollary}\label{more}
Both conclusions of Theorem~\ref{main} hold for the ordinary cube whenever
\[
 0<p\le p_C=\frac{3\log70}{\log M}=0.3568524\ldots .
\]
For distinguished stickers the analogous conclusions, with $M$ replaced by $a=24!/2$ throughout and the labelled diameter, hold for
\[
 0<p\le p_L=\frac{3\log(8!/2)}{\log a}.
\]
The constants in the error bounds may depend on $p$.
\end{corollary}
\begin{proof}
In the labelled case use the trivial initial subgroup and replace $m_k$ of Lemma~\ref{orbit} by $k!/2$, the number of arrangements within the alternating orbit. Write $m_{24}$ for $M$ or $a$ as appropriate. For a set $B$ write $w(B)$ for its probability at the given depth. The required orbit bound is $m_{24}^{w(B)}$. In the order of the five rows of the table in Lemma~\ref{orbit}, the maximum weights are
\[
 p/3,\quad p,\quad 1/3,\quad (1+2p)/3,\quad 1 .
\]
These follow by listing the axes used by quarter turns and those used only by half turns. The second inequality gives the stated upper endpoint $p_*=3\log m_8/\log m_{24}$. The first follows from the second. For the third and fourth at $p_*$ it suffices that $m_{16}^3\ge m_{24}m_8^3$, true by direct multiplication in both cases. Larger values of $p$ require another estimate.

Replace $\beta$ everywhere by $1-w(B)$ and use the weighted clock average in \eqref{prod}. In the short experiment each single parent letter has probability at least $c_p s$. The finite group comparisons and clock estimates use only fixed positive rates and the same support. Thus \eqref{second} and \eqref{adapt} still hold and the accumulation and sparse projection estimates are unchanged up to constants. On one slice the eigenvalues are among $1,-p,2p-1$, bounded away from $-1$ for fixed $0<p<1$. Two successive moves on a common slice still give a stochastic decomposition with weight $c_p/n$ on $(I+P)/2$. This proves the integer-time statements. For the labelled diameter use \cite[Corollaries 6.5 and 7.41]{g}.
\end{proof}

\section{The cost of repeating a slice}\label{memory}
We prove Theorem~\ref{repeat}. Write $d=3n$. Temporarily impose only the order-four relations on each slice, reducing a word in the free product of $d$ cyclic groups of order four. Combine consecutive powers of a single slice, deleting identity powers until the word is reduced. This operation preserves the cube endpoint. Let $W_k$ be the endpoint kernel of a uniform reduced word of length $k$, with $W_0=I$. This use of a covering graph is related to the tree comparison for nonbacktracking walks in \cite[Section 2.3]{ls}. The covering graph here is a tree of four-vertex cliques.

\begin{lemma}\label{radial}
For the repeat rule at each fixed time, conditional on its reduced length $K$, the reduced word is uniform. Moreover, for $k,j\ge0$,
\[
 \sup_x\|W_{k+j}(x,\cdot)-(W_k W_j)(x,\cdot)\|_{\TV}\le 1/d.
\]
\end{lemma}
\begin{proof}
Each vertex belongs to $d$ cliques, one per slice. Conditional on the previous edge, choose its clique with probability $r$ and each other clique with probability $(1-r)/(d-1)$, then one of the three other vertices uniformly. The first clique is uniform. This description is invariant under rooted graph automorphisms. They act transitively on each sphere since at any new vertex all forward cliques and their three new vertices may be permuted, extending recursively. Thus the endpoint on the cover is uniform given distance. For the kernel bound join independent uniform reduced words. Only a matching pair of slices at the join requires resampling the second word to obtain a uniform reduced concatenation. This event has probability $1/d$ when both are nonempty.
\end{proof}

\subsection{Transferring the cutoff to the no-repeat rule}
Let $B_n=(L/4)b_n$ and $E_n=b_n\log\log n/\log n$. By the proof of Theorem~\ref{main} there is an integer $t=B_n+O(E_n)$ with $\sup_x\|P^t(x,\cdot)-\pi\|_{\TV}=o(1)$. In the independent walk the reduced length away from zero has increments $1,0,-1$ of probabilities $1-1/d,2/(3d),1/(3d)$. At zero the increment is one. Hence with $u=t/d$,
\begin{equation}\label{speed}
 K=t-4u/3+O_{\mathbb P}(\sqrt u).
\end{equation}
Indeed the martingale of centred increments has variance $O(t/d)$. The expected number of visits to zero is bounded, since the probability of returning from one is at most $1/(3(d-1))$ by stopping the harmonic function $(3(d-1))^{-k}$ at zero or a high level.

A mixture close to stationarity need not have its components close. We give the transfer explicitly. Put $a_0=\lfloor t-4u/3\rfloor$, $w=\lceil u^{2/3}\rceil$, $s=\lceil u^{3/4}\rceil$, $k_0=a_0+s$. With probability $1-o(1)$, $|K-a_0|\le w$. For those lengths, by Lemma~\ref{radial}, we may follow the reduced prefix by $j=k_0-K$ independent moves at TV cost at most $(1+j)/d$, since an independent suffix is uniformly reduced conditional on no repeated neighbour. This is $o(1)$ uniformly. For $0\le f\le1$ set
\[
 G=\min\left(1,\sum_{|i-s|\le w+1}|(I-P)P^i f|\right).
\]
Then $|P^jf-P^sf|\le G$ and $\pi G=O(w/s)$ by the spectral bound in Section~\ref{integer}. Average the comparison over $K$. The prefix law averaged over all lengths is $P^t$, so
\[
 |W_{k_0}f(x)-P^{t+s}f(x)|\le o(1)+P^tG(x)=o(1)
\]
uniformly. Thus $W_k$ is within $o(1)$ of uniform for every $k\ge k_0$ by the join bound. Here $k_0=B_n+O(E_n)$. The reduction removes $(4/3+o_{\mathbb P}(1))t/d$ turns at this scale. Determining the difference of the two mixing times at equal error would require a finer comparison.

\subsection{Uniformity in the persistence parameter}
Fix a deterministic time $t$ for the repeat rule and let
\[
 v_r=\frac{3(1-r)}{3+r},\qquad T=v_r t.
\]
We show, uniformly for $T\to\infty$ and $0\le r<1$, that with probability $1-o(1)$ the reduced length satisfies
\begin{equation}\label{runspeed}
 T-C(T^{2/3}+T/\sqrt d)\le K\le T+CT^{2/3}.
\end{equation}
First combine powers within the original maximal runs of a slice. Successive run lengths before truncation are independent geometric variables $G$ with parameter $1-r$ on the positive integers. A complete run is nonidentity with probability
\[
 \frac34(1-\E(-1/3)^G)=\frac3{3+r}.
\]
This follows by summing powers modulo four or by the recursion for the probability of zero. The number of started runs is $1+\operatorname{Bin}(t-1,1-r)$. With probability $1-O(T^{-1/3})$ it differs from $(1-r)t$ by at most $2T^{2/3}$. Compare the nonidentity count with that of the first $\lfloor(1-r)t\rfloor$ complete runs in the infinite sequence. The counts differ by at most the index discrepancy plus one for truncation. The latter count is binomial with mean $T+O(1)$, so Chebyshev proves the desired estimate before reduction across runs. This argument does not condition the lengths on the number of runs.

Expose all run lengths and powers first. Each run slice after the first is uniform among the $d-1$ alternatives to the preceding run slice, even given the preceding reduction. A nonidentity run thus matches the current top slice with conditional probability at most $1/(d-1)$. Each such event loses at most two units from the length that would be obtained by appending the run. The expected total loss is $O(T/d)$. Markov's inequality proves \eqref{runspeed}.

For $T\ge B_n+C'E_n$ with $C'$ sufficiently large, the lower bound in \eqref{runspeed} exceeds $k_0$ for all large $n$, uniformly through all later times. Lemma~\ref{radial} and the preceding transfer give distance $o(1)$. Conversely, for $T\le B_n-C'E_n$ the walk is with high probability supported on a ball of radius $B_n-C'E_n/2$ by the upper bound in \eqref{runspeed}. For bounded $T$ the run count alone suffices by Markov's inequality. The ball contains at most $\sum_{i\le B_n-C'E_n/2}(9n)^i=o(M^{N(N-1)})$ states. The distance tends to one, proving both threshold assertions.

\subsection{The window for fixed positive persistence}
Let $R$ be the transition on position and previous slice. In this paragraph only, $R$ denotes this augmented kernel. Then
\[
 R^2\ \ge\ \frac{r^2}3 I+\frac{2r}3 R
\]
entrywise. Two repeats of the old slice with inverse powers supply the identity term. Choosing any permitted slice and then repeating it with a noncancelling power supplies the second term, since conditional on noncancellation the resulting power is uniform. These events are disjoint. Thus $R^2$ contains $(I+R)/2$ with weight $2r^2/3$, and the remaining stochastic kernel commutes with $R$. The binomial smoothing argument of Section~\ref{integer}, starting after the first turn and projecting onto the position, bounds successive changes in distance by $C/(r\sqrt t)$ for $t\ge 2$. Telescope between the thresholds as before. For the permanent convention the step before its threshold still has distance greater than the tolerance by minimality. This completes the proof of Theorem~\ref{repeat}.

\paragraph{Verification.}
The supplementary program \texttt{check.py} checks Lemma~\ref{orbit} for both depth roles and both orbit orientations, aggregating masks with identical components. The GAP script \texttt{groups.g} checks the linked group, generation with every face conjugate, the common-frame parent group and both own-data normal closures. Wing locations determine their orientations by handedness. The program \texttt{audit.py} reconstructs the supports separately, checks the two weighted endpoints by integer arithmetic, and compares reduced-word probabilities with a length recursion on small alphabets. These checks cover finite inputs only.

\paragraph{Acknowledgment of AI assistance.}
OpenAI Codex developed the adaptation and extensions, drafted and revised the manuscript, searched the literature, and wrote and ran the verification programs. Hough's entropy and projection arguments are the basis of the upper bound.

\appendix
\section{Checking the finite group orders}
The following is the complete file \texttt{groups.g} for GAP~4. The function \texttt{Points} lists positions with the specified absolute coordinates in any order. \texttt{Moves} includes both senses of a quarter turn. The loop closing the parent group under conjugation uses only the leaf and outer generators. Equality of successive orders implies equality of nested groups.
{\small
\begin{verbatim}
# Exact geometric checks for the finite templates. Run gap -q -b groups.g
CheckOrder := function(label, grp, expected)
    if Size(grp) <> expected then Error(label, ": wrong order"); fi;
    Print(label," verified\n");
end;;
Points := function(t)
    return Filtered(Tuples([-3..3],3),p->SortedList(List(p,AbsInt))=t);
end;;
Rot := function(p,i,d)
    local q,j,k;
    if p[i]<>d then return p; fi;
    q:=ShallowCopy(p);
    j:=1+(i mod 3); k:=1+(j mod 3);
    q[j]:=-p[k]; q[k]:=p[j];
    return q;
end;;
Moves := function(slots,d)
    local a,i,s,p;
    a:=[];
    for i in [1..3] do
        for s in Set([d,-d]) do
            p:=PermList(List(slots,x->Position(slots,Rot(x,i,s))));
            Add(a,p);Add(a,p^-1);
        od;
    od;
    return a;
end;;
a:=Factorial(24)/2;;
slots:=Points([1,2,3]);;
F:=Moves(slots,3);;
V:=[];;
for i in [1,2] do
    L:=Moves(slots,i); V:=Moves(slots,3-i);
    linkedCycles:=Group(Concatenation(
        List(L,b->List(V,v->v*b*v^-1*b^-1))));
    CheckOrder("linked commutators",linkedCycles,a);
    for f in F do
        CheckOrder("linked and face conjugate",
            ClosureGroup(linkedCycles,linkedCycles^f),a^2);
    od;
    G:=Group(Concatenation(L,F,V));
    CheckOrder("pair parent normal closure",
        NormalClosure(G,Group(V)),2*a^2);
    frames:=Group(Concatenation(L,F));
    # Generate using only conjugation by the leaf and face subgroup.
    H:=Group(V);
    repeat
        old:=Size(H);
        for u in GeneratorsOfGroup(frames) do H:=ClosureGroup(H,H^u); od;
    until Size(H)=old;
    CheckOrder("parent letters under common frames",H,2*a^2);
od;
for odd in [0,1] do
    slots:=Concatenation(Points([1,1,3]),Points([1,3,3]));
    if odd=1 then Append(slots,Points([0,1,3])); fi;
    L:=Moves(slots,1); F:=Moves(slots,3);
    if odd=1 then Append(F,Moves(slots,0)); fi;
    G:=Group(Concatenation(L,F));
    CheckOrder("own data private normal closure",
        NormalClosure(G,Group(L)),2*a^(2+odd));
od;
Print("All template checks passed.\n");
QUIT;
\end{verbatim}
}
\begingroup\small\raggedright

\endgroup
\end{document}